\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{microtype,enumitem}
\usepackage[affil-it]{authblk}

\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Strict composition and weak object units for tricategories},pdfauthor={Zhenyu Sun}}
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\G}{\mathcal G}
\newcommand{\T}{\mathcal T}
\newcommand{\Sg}{\mathcal S}
\newcommand{\U}{\mathcal U}
\newcommand{\cat}{\mathbf{2Cat}}
\newcommand{\ncat}{\mathbf{2Cat}_{\mathrm{n}}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\nf}{\operatorname{nf}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\sm}{\mathbin{\star}}
\newcommand{\se}{\mathbin{;}}
\newcommand{\tens}{\mathbin{\otimes}}
\newcommand{\fdel}{\underline{\Delta}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\trieq}{\simeq_{\mathrm{tri}}}
\title{Strict composition and weak object units\\for tricategories}
\author{\href{https://orcid.org/0009-0009-6587-8221}{Zhenyu Sun}}
\date{}
\begin{document}
\maketitle
\vspace{-2.2em}

\begin{abstract}
Every tricategory is triequivalent to one with strict hom 2-categories, strictly associative strict 2-functorial composition on cartesian products, and weak units at objects. We construct the replacement from a Gray-category using nonempty words and planar diagrams. Normalization takes at most $N(N-1)/2$ forward exchanges for $N$ events, and this bound is sharp. It supplies the compositor of an evaluation that admits an explicit section. A block exchange recovers the Gray interchanger, and contraction at the weak unit recovers the braiding.

The diagrams also define a fair category in strict 2-categories. A strict Gray-functor induces a fair equimorphism exactly when it is a triequivalence. The realization of this fair model has the weak homotopy type of the original classifying space. In particular, every CW homotopy 3-type is realized by a fair 3-groupoid of this form.
\end{abstract}

\tableofcontents

\section{Introduction}

Two 2-cells acting on adjacent parts of a string of 1-cells can be executed in either order. In a Gray-category the two composites are related by an invertible 3-cell, the interchanger. When both parts are identity 1-cells, this comparison can encode a nonsymmetric braiding. How can one make the two composites equal while retaining that braiding?

We distinguish a wire labelled by an identity from the absence of a wire. With two wires present we can put one event on each and impose strict interchange. To compose two endomorphisms of a single wire in this way, we must first expand the wire into two and finally contract them back to one. The intervening expansion and contraction are removable by a 3-cell. Comparing the contractions for the two orders of execution recovers the braiding.

\paragraph{Representation.}
We work in a fixed universe, enlarging it for the constructions when necessary. By a \emph{locally strict tricategory with weak object units} we mean a tricategory~$\Sg$ whose homs are strict 2-categories, with strictly associative strict 2-functors
\begin{equation*}
 M\colon\Sg(x,y)\times\Sg(y,z)\longrightarrow\Sg(x,z)
\end{equation*}
for composition, identity associativity and pentagon data, and pseudonatural adjoint equivalences for the unitors with the invertible unit modifications. We impose no invertibility conditions on general cells. A triequivalence is a trihomomorphism that is locally a biequivalence and essentially surjective up to equivalence on objects.

\begin{theorem}\label{main}
Every tricategory~$\T$ admits a Gray-category~$\G$ and a locally strict tricategory~$\Sg$ with weak object units fitting into triequivalences
\begin{equation*}
 \T\ \trieq\ \G\ \xleftarrow{\ E\ }\ \Sg\,.
\end{equation*}
For each Gray-category~$\G$ the replacement~$\Sg=\Sg(\G)$ can be chosen as follows.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item The map~$E$ fixes objects. There is a trihomomorphism~$J\colon\G\to\Sg$ with~$EJ=\id_{\G}$.
\item The semicategory underlying~$\Sg$ carries a fair category structure~$X_{\G}$ in strict 2-categories. Its unit fibres contain the chosen units and their contractions.
\item The assignment~$\G\mapsto X_{\G}$ is functorial for strict Gray-functors. A strict Gray-functor~$F$ is a triequivalence exactly when~$X_F$ is a fair equimorphism.
\end{enumerate}
\end{theorem}

The coherence theorem of Gordon, Power and Street~\cite{GPS}, in the form developed by Gurski~\cite[\S\S9.4 and~10.1]{Gur}, gives the first triequivalence. For the second we use words of positive length as 1-cells and boxes with nonempty input and output as generators of 2-cells. Each box occurrence occupies an interval which stays fixed when independent events change order. This gives a coherent normal form with a sharp bound of~$\binom N2$ exchanges for~$N$ events. In particular one can normalize a stack of normal diagrams without changing the internal order of either diagram.

The decisive calculation is the block identity~\eqref{blockeq}. Normalizing a rectangle by columns instead of rows introduces exactly the Gray interchanger. Conjugating the stacking of 3-cells by the normalization comparisons then gives strict interchange in~$\Sg$ (Proposition~\ref{strict}). The same calculation makes the unit constraints lift from identity cells. Propositions~\ref{units} and~\ref{section} give~$E$ and~$J$, and Propositions~\ref{barprop} and~\ref{detect} complete the proof of Theorem~\ref{main}.

\paragraph{Weak units and homotopy types.}
In Simpson's formulation~\cite[\S7]{Sim}, an object unit acts by equivalences on either side and is equivalent to its square. Here the two actions are pseudonaturally equivalent to the identity, and either unitor at~$e_x$ exhibits~$e_x^2\simeq e_x$. Theorem~\ref{main} addresses the representation problem in dimension three. Simpson's Conjecture~2 concerns an equivalence of localizations. Such a comparison would also have to account for morphisms after localization and for objects outside the image of our construction.

Kock introduced fair categories and studied their relation to weak units in the locally strict one-object case~\cite[\S6]{Kock}. Joyal and Kock proved coherence for such units~\cite{JK} and showed that every braided monoidal category occurs as the endomorphism category of one~\cite{JK3}. Their homotopy-theoretic application treats connected, simply connected 3-types~\cite[Corollary~7.9]{Kock}. Here we construct the tricategory and the fair category on the same data for arbitrary object sets. Theorem~\ref{space} compares a realization of the coloured nerve with the classifying space of~$\T$. Corollary~\ref{types} applies to 3-types with arbitrary fundamental group. Proposition~\ref{braiding} identifies the braiding obtained by contraction at the chosen unit with the original Gray braiding.

For comparison, Chanavat and Hadzihasanovic~\cite[\S4.3 and Theorem~4.43]{CH} study semi-strictification with strict composition of round pasting diagrams. Sun~\cite{Sun} studies a recursive nonunital globular model in dimension four. Our construction uses the strict hom 2-categories of a Gray-category to specify the individual 3-cells over each boundary. This yields cartesian composition on every composable pair and retains strict local identities.

\section{Gray interchangers}\label{gray}

Fix a Gray-category~$\G$. Read paths and composites of 2-cells in execution order, writing~$fg$ and~$a\se b$, respectively. For 3-cells write~$v\circ u$ with~$u$ first, and use~$\sm$ for the operation induced by~$\se$ in a strict hom 2-category. We use~$1$ for an identity in the dimension determined by its subscript or its context.

We use the left-first cubical presentation of Gray composition. Thus the normal pseudofunctor
\begin{equation*}
 P\colon\G(x,y)\times\G(y,z)\longrightarrow\G(x,z)
\end{equation*}
sends~$(a\colon f\Rightarrow f',b\colon g\Rightarrow g')$ to~$(ag)\se(f'b)$. Its compositor
\begin{equation}\label{chi}
 \chi_{a,b;c,d}\colon P(a,b)\se P(c,d)\Longrightarrow P(a\se c,b\se d)
\end{equation}
moves the event~$c$ on the left past the earlier event~$b$ on the right. It is the Gray interchanger with the surrounding cells attached. It is an identity if either~$b$ or~$c$ is an identity. The reverse move uses the inverse 3-cell. In particular it does not exchange the spatial positions of the two events. Whiskering by a fixed 1-cell is strict.

\paragraph{Products of several factors.}
First observe that crossing a composite past a single event factors into successive crossings. Indeed, apply the compositor axiom for~$P$ to three single-coordinate arrows, two consecutive ones in the same coordinate. Grouping those two first uses strictness in one variable. Grouping the crossing pair first gives the successive crossings, since an ordered pair has identity compositor.

The two bracketings of the ternary product agree as pseudofunctors. Indeed, enriched associativity identifies their values on objects, on single-coordinate cells and on the generating interchangers. Both bracketings execute the three coordinates from left to right. To compare their compositors, take two successive rows~$(a,b,c)$ and~$(d,e,f)$. One bracketing moves~$d$ through~$c$, then~$e$ through~$c$, then~$d$ through~$b$. The other makes the first move and performs the remaining two in the opposite order. After the first move the pairs occupy disjoint time intervals, so their 3-cells commute by strict interchange in the hom 2-category.

Write~$P_r$ for the resulting product on~$r$ factors, with~$P_1=\id$ and~$P_0$ the constant strict functor selecting the identity at the specified object. Inserting~$P_0$ has no effect, including on compositors, by the strict enriched unit laws. With products written as tuples we have
\begin{equation}\label{subst}
 P_k(P_{r_1}\times\cdots\times P_{r_k})=P_{r_1+\cdots+r_k}
\end{equation}
for all matching strings, allowing empty blocks.

\paragraph{Comparisons between executions.}
For a list of arrows in the product 2-category, iterating the compositor gives a comparison from the stack of their images to the image of their composite. The pseudofunctor axiom makes this independent of bracketing. When adjacent arrows act in distinct coordinates, they commute in the product. In increasing coordinate order their pair comparison is an identity. In decreasing order it is the elementary interchanger. Grouping this pair first therefore identifies the comparison before an adjacent sorting step with the comparison after it preceded by the interchanger.

Two consequences will be used repeatedly. Moving one string of events through a disjoint string gives the interchanger for the two composites, by grouping each string first and using strictness in one variable. For three events on separate blocks in reverse order, the two three-step sorts give the same 3-cell, since each gives the comparison to increasing order. Untouched factors can be included as constant coordinates. This last equality is the braid relation, with no symmetry assumption.

\section{Positive histories}\label{histories}

Let~$\Sg$ have the objects of~$\G$. A 1-cell~$p\colon x\to y$ is a nonempty word of composable 1-cells of~$\G$ from~$x$ to~$y$. Denote its composite by~$|p|$ and its length by~$\ell(p)$. In particular~$[1_x]$ occupies one position. For parallel words~$u,v$ and any 2-cell~$a\colon |u|\Rightarrow |v|$, introduce a box~$[u,v;a]$. Both the input and the output have positive length. A box with an identity label is still a box.

A \emph{history} starts at a specified word and records a finite sequence of events. An event replaces a contiguous subword~$u$ by~$v$ using such a box. Its offset is the number of letters preceding~$u$. In a word~$l\,u\,r$ the event evaluates to~$|l|a|r|$, where an empty context acts trivially. Stacking these whiskered labels in time order gives~$\ev(h)$ for the whole history~$h$. The empty history at~$p$ evaluates to~$1_{|p|}$.

\paragraph{Exchanging independent events.}
Write~$(a,i)$ for a box occurrence at offset~$i$, and~$m_a,n_a$ for its input and output lengths. Orient the exchange of two independent adjacent events so that the event on the left takes place first. The rule is
\begin{equation}\label{sort}
 (a,i)(b,j)\longrightarrow (b,j)(a,i+n_b-m_b)
 \qquad\text{if}\quad j+m_b\le i\,.
\end{equation}
The input of~$b$ lies entirely to the left of the output of~$a$, so it was already available before~$a$. Its replacement shifts the offset of~$a$ by~$n_b-m_b$. The condition includes equality. The comparison for this step is the interchanger of Section~\ref{gray}, whiskered by the unchanged context and stacked with identities on the rest of the history. Wires between the two boxes may be grouped with either block, since whiskering an interchanger gives the interchanger with that fixed factor inserted.

A \emph{diagram}~$A\colon p\Rightarrow q$ is a history from~$p$ to~$q$ modulo~\eqref{sort} and its inverse. Stacking~$A\se B$ is concatenation. Juxtaposition~$A\tens B$ runs the left history first and the right history second, adjoining the exterior wires in each case. An exchange remains an exchange in any such context. Both operations are strictly associative, and the empty histories~$1_p$ are strict stacking units with~$1_p\tens 1_q=1_{pq}$. Moving the middle two histories past each other gives the equality of diagrams
\begin{equation}\label{rect}
 (A\tens B)\se(C\tens D)=(A\se C)\tens(B\se D)\,.
\end{equation}

\subsection{An invariant of each occurrence}

Offsets change under exchange, even when the same box moves only once. We attach a fixed interval to each occurrence so that the test for an exchange no longer depends on the intervening changes of length.

Give the initial wires consecutive unit intervals in~$[0,\ell(p)]$. At an event~$a$, take the union~$I_a=[L_a,R_a]$ of its input intervals and subdivide it into~$n_a$ equal intervals, in order, for the outputs. Every frontier is a partition into intervals of positive length, meeting only at endpoints. For two consecutive events~$a,b$ the test in~\eqref{sort} is exactly
\begin{equation}\label{support}
 R_b\le L_a\,.
\end{equation}
Indeed the outputs of~$a$ occupy all of~$I_a$. Under~\eqref{support} the two replacements change disjoint parts of the partition, with at most a common endpoint. Their intervals and the entire decorated frontier after both events are unchanged by the exchange. Thus each occurrence, followed through any sequence of exchanges in either direction, retains its interval.

\begin{lemma}[Normalization with comparisons]\label{sortlemma}
Every diagram~$A$ has a unique irreducible history~$\nf(A)$. All paths of exchanges and inverse exchanges between fixed histories induce the same invertible 3-cell in~$\G$. For a history of~$N$ events every forward reduction has at most~$\binom N2$ steps, and this bound is sharp.
\end{lemma}

\begin{proof}
Count the strict inversions of the midpoints of the event intervals in execution order. A step exchanges adjacent midpoints in strictly decreasing order and leaves all the others fixed. It removes exactly one inversion, proving termination and the bound. The empty history on one wire attains zero for~$N=0$. For~$N>0$, put one unary event on each of~$N$ wires and run them from right to left. Every adjacent inversion is then a legal exchange. The only normal order is left to right, so every complete reduction uses all~$\binom N2$ steps.

Two possible first steps on disjoint pairs commute, since the first pair leaves the same frontier in either order. The corresponding 3-cells commute by strict interchange in the hom. For an overlap~$a,b,c$ we have~$R_c\le L_b$ and~$R_b\le L_a$. All three inputs are therefore available on the frontier before~$a$. The two reductions
\begin{equation*}
 abc\longrightarrow bac\longrightarrow bca\longrightarrow cba\,,
 \qquad
 abc\longrightarrow acb\longrightarrow cab\longrightarrow cba
\end{equation*}
end at the same list with the same offsets, since both perform the same three replacements in the final order. Their 3-cells agree by the braid relation of Section~\ref{gray}.

Induct on the inversion count. Each of the two first steps in a branching can be continued to the common history just described. By induction the normal endpoint and the comparison from either successor are independent of its continuation. Commutativity of the branching now proves both assertions at the original history. Denote the resulting comparison by~$r_h$. For a step~$s\colon h\to h'$ we have~$r_h=r_{h'}\circ\ev(s)$. The normal endpoint is consequently constant along zigzags, and the comparison along any zigzag from~$h$ to~$k$ is~$r_k^{-1}\circ r_h$. The argument permits repeated labels.
\end{proof}

This proof uses positivity on both sides of a box. It allows disconnected diagrams and untouched wires. Delpeuch and Vicary prove termination, a cubic bound and confluence for oriented exchanges of boundary-connected string diagrams~\cite[Corollary~2.16, Theorem~3.4, Lemma~4.1 and Theorem~4.2]{DelV}. For positive boxes the interval invariant gives the sharp quadratic bound, and the branching argument also identifies the comparison 3-cells. For Gray pasting schemes, Di Vittorio proves contractibility of the choices of composite~\cite[Theorems~4.16 and~4.24]{DV}. Di Vittorio and Lobbia study interchange of 3-cells under these comparisons~\cite{DVL}. We need in addition the behaviour of a specific normal representative under the two operations in~\eqref{rect}.

\subsection{Normal blocks and stacking}

Put~$Ep=|p|$ and~$EA=\ev(\nf(A))$. Two normal histories run side by side, left first, are already in normal order. At their join the first right event cannot lie to the left of the last left event. Hence
\begin{equation}\label{exact}
 E(A\tens B)=P(EA,EB)\,,\qquad E1_p=1_{|p|}\,.
\end{equation}
For a stack let
\begin{equation}\label{c}
 c_{A,B}\colon EA\se EB\Longrightarrow E(A\se B)
\end{equation}
be the comparison for normalizing the concatenation of the two normal histories. It is an identity if either history is empty. By Lemma~\ref{sortlemma}, normalizing a triple in the two possible stages gives
\begin{equation}\label{cocycle}
 c_{A\se B,C}\circ(c_{A,B}\sm 1)
 =c_{A,B\se C}\circ(1\sm c_{B,C})\,.
\end{equation}

Call a diagram \emph{neutral} if every box has an identity label. Such a box can change the word while keeping its composite fixed. Every neutral diagram evaluates to an identity. To use these diagrams as constraints we also need control of the comparisons at their boundaries.

\begin{lemma}[Shuffling normal blocks]\label{shuffle}
Every reduction of a concatenation of normal histories preserves the order within each history. For block sizes~$s_1,\dots,s_k$ it uses at most~$\sum_{i<j}s_i s_j$ exchanges, and this bound is sharp for each list of block sizes. In particular, for composable diagrams we have
\begin{equation}\label{neutralc}
 c_{N,A}=1\,,\qquad c_{A,N}=1\qquad\text{if $N$ is neutral}\,.
\end{equation}
Also~$c_{A,B}=1$ whenever the common word at the join has length one.
\end{lemma}

\begin{proof}
Assign intervals once for the whole concatenation. The legality of an adjacent exchange within an original block is unchanged by this choice of incoming partition, since~\eqref{sort} tests only offsets and arities. At the first exchange internal to a block the two events would have to be consecutive in the original block. By invariance of their intervals the test~\eqref{support} would already have allowed that exchange in the original normal block, a contradiction. Each pair from different blocks can cross at most once, since a crossing puts its fixed midpoints in increasing order. For equality take~$k$ wires numbered from right to left. Run~$s_i$ unary events on wire~$i$ as block~$i$, in increasing order of~$i$. Each block is normal. In the final left-to-right order every pair on distinct wires has reversed its execution order, so the number of exchanges is exactly~$\sum_{i<j}s_i s_j$.

For two blocks with one neutral, every crossing therefore involves an identity label. Finally, at a one-letter join between nonempty histories the last event of the first block produces the sole wire and the first event of the next block consumes it. No reduction can start there.
\end{proof}

\begin{lemma}[Block identity]\label{block}
For any rectangle as in~\eqref{rect} we have
\begin{equation}\label{blockeq}
 c_{A\tens B,C\tens D}
 =P(c_{A,C},c_{B,D})\circ\chi_{EA,EB;EC,ED}\,.
\end{equation}
\end{lemma}

\begin{proof}
Start with four normal lists in the order~$A,B,C,D$, in their exterior contexts. Move the entire~$C$ list past~$B$. The string comparison of Section~\ref{gray} identifies this step with~$\chi_{EA,EB;EC,ED}$. Normalize the left stack~$A,C$ and the right stack~$B,D$. In the left-first execution these comparisons give~$P(c_{A,C},c_{B,D})$. The result is normal by~\eqref{exact}. Lemma~\ref{sortlemma} identifies the composite with the direct normalization of the two rows.
\end{proof}

\paragraph{Finite verification.}
The script \texttt{anc/check\_simpson3.py} enumerates history shapes on a single wire type with at most five events, each of input and output length one or two. During enumeration every frontier has width one through four. All forward reductions are then followed without a width cutoff. For each starting history the script checks interval invariance, inversion counts, terminal lists with named occurrences, and equality of the Artin actions of the reduction words on free generators. It also checks the shuffle condition at every split into two normal blocks. The $210\,320$ starting histories have $5\,393$ initial occurrences of overlapping reductions and $111\,625$ splits into two normal blocks with reducible concatenation. The $367\,232$ complete reductions include the zero-step paths at normal histories. The largest intermediate width is six. These finite checks concern the exchange rule alone. The proofs do not depend on them.

\section{Strict composition}\label{composition}

The two orders of execution in~\eqref{rect} are now equal as diagrams. Their evaluations before normalization can still differ. We use the comparisons of their evaluations to define stacking one dimension higher.

For parallel diagrams~$A,A'\colon p\Rightarrow q$ put
\begin{equation}\label{3cells}
 \Sg_3(A,A')=\G_3(EA,EA')\,.
\end{equation}
A 3-cell has the specified boundary~$(A,A')$ and a label in the set on the right. Evaluation is bijective for each fixed boundary. An identity label can thus give an isomorphism between distinct diagrams. Composition~$\circ$ and its identities are inherited from~$\G$. For~$u\colon A\Rightarrow A'$ and~$v\colon B\Rightarrow B'$ define the labels of the two remaining operations, whenever the boundaries match, by
\begin{align}
 E(u\se v)&=c_{A',B'}\circ(Eu\sm Ev)\circ c_{A,B}^{-1}\,,\label{transport}\\
 E(u\tens v)&=P(Eu,Ev)\,.\label{horizontal}
\end{align}

\begin{proposition}\label{strict}
The homs~$\Sg(x,y)$ are strict 2-categories. Concatenation and juxtaposition give strictly associative strict 2-functors
\begin{equation*}
 M\colon\Sg(x,y)\times\Sg(y,z)\longrightarrow\Sg(x,z)\,.
\end{equation*}
Evaluation with compositor~$c$ gives normal pseudofunctors~$E_{xy}\colon\Sg(x,y)\to\G(x,y)$ which are biequivalences and satisfy
\begin{equation}\label{strong}
 E_{xz}M=P(E_{xy}\times E_{yz})
\end{equation}
as pseudofunctors.
\end{proposition}

\begin{proof}
In a composite of two stacked pairs, the inner comparisons in~\eqref{transport} cancel. Thus stacking preserves~$\circ$ and its identities. Both bracketings of a threefold stack conjugate the same operation on labels by the two sides of~\eqref{cocycle}, at source and target. They agree. Empty histories give strict local units. These calculations also give the pseudofunctor axioms for~$E_{xy}$, since~\eqref{transport} is precisely naturality of~$c$.

For the middle-four law let~$u,v,w,t$ go from the four entries~$A,B,C,D$ of~\eqref{rect} to a primed rectangle. Abbreviate their labels by the same letters and put~$\chi=\chi_{EA,EB;EC,ED}$, with~$\chi'$ for the primed rectangle. Naturality gives
\begin{equation*}
 \chi'\circ\bigl(P(u,v)\sm P(w,t)\bigr)\circ\chi^{-1}=P(u\sm w,v\sm t)\,.
\end{equation*}
Substituting~\eqref{blockeq} at both ends of~\eqref{transport} therefore gives
\begin{align*}
 E\bigl((u\tens v)\se(w\tens t)\bigr)
 &=P(c_{A',C'},c_{B',D'})\circ P(u\sm w,v\sm t)\circ P(c_{A,C}^{-1},c_{B,D}^{-1})\\
 &=E\bigl((u\se w)\tens(v\se t)\bigr)\,.
\end{align*}
The boundaries agree by~\eqref{rect}, so~\eqref{3cells} proves equality in~$\Sg$. The action of~$P$ on hom categories preserves top composition and identities. This proves strict 2-functoriality. Strict associativity follows on words and lists by concatenation and on labels by~\eqref{subst}. In~\eqref{strong}, equality on cells follows from~\eqref{exact} and~\eqref{horizontal}. Normality gives agreement on units, and~\eqref{blockeq} gives exactly the equality on compositors.

Every object~$f$ of~$\G(x,y)$ is represented by~$[f]$. For each~$p,q$ every~$a\colon |p|\Rightarrow |q|$ is represented by the single box~$[p,q;a]$. The resulting functor on each hom category is fully faithful by~\eqref{3cells} and surjective on objects. This proves the local biequivalences.
\end{proof}

To see where the Gray comparison occurs, take~$A\colon p\Rightarrow p'$ and~$B\colon q\Rightarrow q'$. In~$\Sg$ one has
\begin{equation}\label{twoorders}
 (A\tens 1_q)\se(1_{p'}\tens B)
 =A\tens B=(1_p\tens B)\se(A\tens 1_{q'})\,.
\end{equation}
The compositor of~$E$ for the first stack is the identity. For the last stack it is~$\chi_{1,EB;EA,1}$ by~\eqref{blockeq}. Equality of the diagrams leaves this 3-cell free to be nontrivial.

\section{Weak units and a section of evaluation}\label{weak}

The word~$e_x=[1_x]$ acts on a word by adding a wire. Deleting that wire changes the boundary in~$\Sg$, even though it has no effect after evaluation. We first describe how to lift such changes of boundary coherently.

\subsection{Lifting identity comparisons}

\begin{lemma}\label{neutral}
Let~$F,H\colon\mathcal B\to\Sg(x,y)$ be pseudofunctors from a 2-category with~$EF=EH$ as pseudofunctors. For every object~$p$ of~$\mathcal B$ choose a neutral diagram~$\theta_p\colon Fp\Rightarrow Hp$. These components extend uniquely to a pseudonatural transformation~$\theta\colon F\Rightarrow H$ whose naturality cells have identity labels. Between any two such choices there is a unique modification with identity labels. It is invertible, and each such transformation admits a pseudonatural adjoint inverse.
\end{lemma}

\begin{proof}
For~$A\colon p\to q$ the two diagrams in
\begin{equation*}
 \theta_A\colon FA\se\theta_q\Longrightarrow\theta_p\se HA
\end{equation*}
both evaluate to~$EFA$ by~\eqref{neutralc}. Use the identity of this 2-cell as the label. Naturality in a 2-cell~$A\Rightarrow A'$ now reduces by~\eqref{transport} to equality of its images under~$EF$ and~$EH$.

Write~$\phi^F_{A,B}\colon FA\se FB\Rightarrow F(A\se B)$ for the compositor, and likewise for~$H$. For~$B\colon q\to r$, the route starting with~$\phi^F_{A,B}$ and then applying~$\theta_{A\se B}$ has label~$E\phi^F_{A,B}$. The other route first moves~$\theta_r$ through~$FB$ and~$FA$. Its two moves have labels
\begin{equation*}
 c_{FA,\theta_q\se HB}\circ c_{FA,FB\se\theta_r}^{-1}
 \quad\text{and}\quad
 c_{\theta_p\se HA,HB}\circ c_{FA\se\theta_q,HB}^{-1}\,.
\end{equation*}
By~\eqref{cocycle} and~\eqref{neutralc}, the two comparisons at the intermediate boundary agree and cancel. The outer comparisons reduce to~$c_{HA,HB}$ and~$c_{FA,FB}^{-1}$. After the last move, the required equality is therefore
\begin{equation}\label{lift}
 E\phi^F_{A,B}\circ c_{FA,FB}=E\phi^H_{A,B}\circ c_{HA,HB}\,.
\end{equation}
This is equality of the compositors of~$EF$ and~$EH$. Write~$\phi^F_p\colon 1_{Fp}\Rightarrow F(1_p)$ for the unit comparison. By~\eqref{neutralc}, whiskering it by~$\theta_p$ leaves its label unchanged, and likewise for~$H$. The unit axiom therefore reads~$E\phi^F_p=E\phi^H_p$, which holds because~$E$ is normal and~$EF=EH$. In particular~$F$ and~$H$ need not be normal.

For two choices~$\theta,\theta'$ the identity label between their components satisfies the modification square by~\eqref{neutralc}. Uniqueness in both assertions follows from~\eqref{3cells}. For the inverse take the neutral single box from~$Hp$ to~$Fp$ labelled by the identity of~$EFp$. Both composites have neutral components and naturality cells with identity labels, since moving through the two components in turn only stacks a naturality cell with a neutral diagram. The unique modifications to and from the identity transformations give the adjunction. In each triangle the two pastings have the same boundary and identity labels by~\eqref{neutralc}, so they agree by~\eqref{3cells}.
\end{proof}

This construction is closed under precomposition by a pseudofunctor, under composition of the transformations just considered, and under applying~$M$ to a pair of them. For the last assertion use~\eqref{strong} on the endpoint functors and~\eqref{horizontal} on the naturality cells. Postcomposition by~$E$ sends each transformation to an identity transformation, since the extra comparisons at its two boundaries are trivial by~\eqref{neutralc}.

\subsection{The object units}

On~$\Sg(x,y)$ write~$L(p)=e_xp$ and~$R(p)=pe_y$ for the strict 2-functors adjoining an empty strand. By~\eqref{strong} and the Gray unit laws,
\begin{equation}\label{unitstrict}
 EL=E=ER
\end{equation}
as pseudofunctors. We orient both unitors toward the shorter word, as in~\cite[\S\S6.2--6.3]{JK}. For the opposite convention for the right unitor one takes its chosen adjoint inverse and the corresponding mates.

\begin{proposition}\label{units}
The strict composition of Proposition~\ref{strict} extends to a tricategory with object units~$e_x$ and unitor components
\begin{equation}\label{unitors}
 \lambda_p=[e_xp,p;1_{|p|}]\,,\qquad \rho_p=[pe_y,p;1_{|p|}]\,.
\end{equation}
Evaluation is an identity-on-objects triequivalence~$E\colon\Sg\to\G$.
\end{proposition}

\begin{proof}
Take the unit pseudofunctor at~$x$ to be the constant strict functor selecting~$e_x$. Take the associator, its adjunction data and the pentagon modification to be identities. Apply Lemma~\ref{neutral} to~\eqref{unitstrict} with the indicated single boxes and their reverses. This gives the two pseudonatural adjoint equivalences and their unit and counit modifications.

For~$p\colon x\to y$ and~$q\colon y\to z$ the three unit modifications have components
\begin{align*}
 K^\lambda_{p,q}&\colon\lambda_{pq}\Longrightarrow\lambda_p\tens 1_q\,,\\
 K_{p,q}&\colon 1_p\tens\lambda_q\Longrightarrow\rho_p\tens 1_q\,,\\
 K^\rho_{p,q}&\colon 1_p\tens\rho_q\Longrightarrow\rho_{pq}\,.
\end{align*}
Use the identity label in each case. In the middle line the two transformations go from~$(p,q)\mapsto pe_yq$ to~$(p,q)\mapsto pq$. These functors have the same composite with~$E$ by~\eqref{strong} and~\eqref{unitstrict}. The two transformations are of the form in Lemma~\ref{neutral} by closure under~$M$. This proves modification naturality. The outer lines use the same two facts for the insertions~$e_xpq$ and~$pqe_z$.

With strict composition and identity associativity data, the two unit axioms of~\cite[\S6.2, (17)--(18)]{JK} read, for a further~$r\colon z\to w$,
\begin{align*}
 K_{p,qr}&=(K_{p,q}\tens 1_{1_r})\circ(1_{1_p}\tens K^\lambda_{q,r})\,,\\
 K_{pq,r}&=(K^\rho_{p,q}\tens 1_{1_r})\circ(1_{1_p}\tens K_{q,r})\,.
\end{align*}
The first compares two ways to remove~$e_y$ from~$pe_yqr$, the second two ways to remove~$e_z$ from~$pqe_zr$. Each side has identity label. These are pointwise equations, so all the indicated object indices are independent. The pentagon coherence is trivial. If the adjoint data are written out, taking mates inserts only neutral components and identity-labelled units and counits. Thus the equations also hold with those choices.

For trihomomorphisms we use the data of~\cite[\S4.3]{Gur}, requiring adjoint equivalences for the unit and binary comparisons in the lax convention of~\cite[Definition~1]{GG}. For~$E$ take both comparisons to be identities. This is possible since~$Ee_x=1_x$ and~\eqref{strong} holds on compositors as well as cells. The images of the unitors, their adjunctions and the three modifications are identities by the lifting calculation. Hence the associativity and the two unit modifications for~$E$ can all be identities. In their coherence equations the only local compositors on structural components have neutral arguments, and the only target interchangers on these components have identity arguments. All are identities. Proposition~\ref{strict} and the object map now give the triequivalence.
\end{proof}

Pseudonaturality here is essential. For~$e=e_x$ let~$A=[e,e;1_{1_x}]$. The diagrams~$(1_e\tens A)\se\lambda_e$ and~$\lambda_e\se A$ have different first boxes. In each case the two events share a wire and admit no exchange. The naturality isomorphism has identity label but distinct source and target.

\subsection{A section by single boxes}

A box may replace the whole boundary of a diagram at once. This gives a section even though evaluation identifies many distinct diagrams. Its local identity comparison connects an empty history to a one-box history.

\begin{proposition}\label{section}
There is a trihomomorphism~$J\colon\G\to\Sg$ with~$EJ=\id_{\G}$. On each hom there is a pseudonatural adjoint equivalence~$J_{xy}E_{xy}\simeq\id_{\Sg(x,y)}$ which evaluates to the identity.
\end{proposition}

\begin{proof}
Take the identity on objects, and put
\begin{equation*}
 Jf=[f]\,,\qquad Ja=[[f],[g];a]\quad(a\colon f\Rightarrow g)\,,\qquad E(Ju)=u
\end{equation*}
for a 3-cell~$u$ with the prescribed lifted boundary. Use identity labels for the local comparisons
\begin{equation*}
 1_{[f]}\Longrightarrow J(1_f)\,,\qquad Ja\se Jb\Longrightarrow J(a\se b)\,.
\end{equation*}
All joins here have one wire. Thus~\eqref{transport} is ordinary stacking of labels, even when the labels are nonidentity 3-cells. This proves naturality and the pseudofunctor laws, and gives~$E_{xy}J_{xy}=\id$ with its comparisons. The local assertion for~$JE$ follows from Lemma~\ref{neutral} with components~$\bigl[[|p|],p;1_{|p|}\bigr]$.

For the binary comparison~$M(J\times J)\Rightarrow JP$ take the contraction
\begin{equation*}
 d_{f,g}=\bigl[[f][g],[fg];1_{fg}\bigr]\,.
\end{equation*}
Both endpoint pseudofunctors evaluate to~$P$ by~\eqref{strong}. Lemma~\ref{neutral} supplies the adjoint equivalence. Here the compositor of~$JP$ has label~$\chi$, while that of~$M(J\times J)$ has identity label. Equation~\eqref{lift} holds because the missing~$\chi$ is precisely the comparison~\eqref{blockeq} on the two juxtaposed rows. The unit comparison has component~$\iota_x=1_{e_x}\colon e_x\Rightarrow J(1_x)$. Its naturality cell over the terminal 2-category goes from~$1_{e_x}$ to the box~$J(1_{1_x})$ and has identity label.

For the associativity and unit modifications let~$f\colon x\to y$, $g\colon y\to z$ and~$h\colon z\to w$. We choose the orientations
\begin{align*}
 \omega_{f,g,h}\colon\quad
 (1_{[f]}\tens d_{g,h})\se d_{f,gh}\se J(1_{fgh})
 &\Longrightarrow (d_{f,g}\tens 1_{[h]})\se d_{fg,h}\,,\\
 \delta_f\colon\quad(\iota_x\tens 1_{[f]})\se d_{1_x,f}\se J(1_f)
 &\Longrightarrow\lambda_{[f]}\,,\\
 \gamma_f\colon\quad(1_{[f]}\tens\iota_y)\se d_{f,1_y}\se J(1_f)
 &\Longrightarrow\rho_{[f]}\,.
\end{align*}
The last box on each left side is the image of the Gray associator or unitor. Such an image of an identity transformation has naturality cells with identity labels by the one-wire calculation. All displayed transformations therefore satisfy the closure conditions following Lemma~\ref{neutral}. Take the unique modifications with identity labels.

In the coherence equations for these modifications, the source structural 2-cells are identities. Their images, the contractions and the target unitors are neutral. The structural 3-cells have identity labels, and so do their whiskerings and composites by~\eqref{neutralc}, \eqref{transport} and~\eqref{horizontal}. This proves the equations at every boundary. 

To check~$EJ$ on all the data, distinguish two reasons why a compositor is trivial. Locally,~$c_{Ja,Jb}=1$ for composable~$a,b$ by the one-wire join. For the binary comparison, take~$a\colon f\Rightarrow f'$ and~$b\colon g\Rightarrow g'$. Its naturality cell has identity label and the extra comparisons are
\begin{equation*}
 c_{Ja\tens Jb,d_{f',g'}}=1\,,\qquad c_{d_{f,g},JP(a,b)}=1
\end{equation*}
by neutrality of~$d$. The unit comparison, the adjunctions and the structural modifications likewise evaluate to identities by neutrality. Thus~$EJ=\id_{\G}$ as a trihomomorphism.
\end{proof}

\section{The fair nerve}\label{fair}

A chosen unit gives one extra wire. For a fair category we need a contractible 2-category of choices, closed under concatenation. We use all positive powers of that wire. Evaluation will identify the effect of forgetting these choices on each coloured ordinal.

\subsection{The unit fibres}

Let~$\cat$ denote the ordinary category of strict 2-categories and strict 2-functors, with biequivalences as equimorphisms. For each~$x$, define a sub-2-category~$\U_x\subset\Sg(x,x)$ as follows. Its objects are~$e_x^m$, $m\ge1$. Its arrows are diagrams in which every wire, including every intermediate wire, is labelled by~$1_x$ and every box by~$1_{1_x}$. Between two parallel such diagrams retain only the 3-cell with identity label. The exchange rule preserves these conditions. Equations~\eqref{neutralc}, \eqref{transport} and~\eqref{horizontal} give closure under stacking and juxtaposition. In general~$\U_x$ is not locally full.

There is a single-box arrow between every pair of powers, and exactly one isomorphism between any two parallel arrows. Thus~$\U_x\to *$ is a biequivalence. The restriction of~$E$ is constant at~$1_x$, including its comparison cells. On~$\U_x\times\Sg(x,y)$ the action by~$M$ and the second projection consequently have equal composites with~$E$. Lemma~\ref{neutral} gives a pseudonatural adjoint equivalence from the action to the projection, with components
\begin{equation}\label{powers}
 [e_x^m p,p;1_{|p|}]\,.
\end{equation}
The right action uses~$[pe_y^m,p;1_{|p|}]$. These comparisons recover~\eqref{unitors} at~$m=1$, and the common contraction~$\lambda_{e_x}=\rho_{e_x}$ belongs to~$\U_x$.

\subsection{Coloured ordinals and the bar construction}

Recall Kock's fat simplex category~$\fdel$ from~\cite[\S\S3.2--3.4]{Kock}. Its objects are nonempty finite ordinals whose consecutive edges are ordinary or coloured. A morphism~$i\colon J\to K$ is an order-preserving injection such that each coloured edge maps to an entirely coloured interval. An ordinary edge may also cover an entirely coloured interval. The projection~$\pi\colon\fdel\to\Delta$ collapses all coloured edges. A morphism is \emph{vertical} if~$\pi i$ is an identity.

A fair category in~$\cat$ is a diagram~$X\colon\fdel^{\op}\to\cat$ with discrete vertex value, with Segal maps that are isomorphisms for concatenation of strings, and with every vertical map acting by a biequivalence~\cite[\S\S4.2--4.5]{Kock}. For~$X_{\G}$ take the vertex, ordinary edge and coloured edge values to be
\begin{equation*}
 O=\operatorname{ob}\G\,,\qquad A=\coprod_{x,y}\Sg(x,y)\,,\qquad U=\coprod_x\U_x\,,
\end{equation*}
where~$O$ is discrete. Both endpoints of~$\U_x$ are~$x$. Use the product of the successive edge factors over~$O$ for a longer string. Equivalently, sum over vertex labellings constant along coloured edges and take ordinary products for each labelling.

For~$i\colon J\to K$, retain the selected vertices of~$K$, discard exterior edges, and multiply along each selected interval. For a coloured edge of~$J$ use multiplication in~$U$. For an ordinary edge first include any~$U$ factors into~$A$. If~$J$ has just one vertex, retain its label. Strict associativity and multiplicativity of the inclusion imply functoriality, and the Segal maps are isomorphisms by construction.

To verify the vertical maps, enlarge the morphisms in~$\cat$ to normal pseudofunctors, obtaining the ordinary category~$\ncat$. In this category~$\G$ has a simplicial bar construction
\begin{equation}\label{bar}
 B_n\G=\coprod_{x_0,\ldots,x_n}\ \prod_{j=1}^n \G(x_{j-1},x_j)\,.
\end{equation}
A monotone map~$a\colon[m]\to[n]$ retains the vertices~$x_{a(i)}$ and applies~$P_{a(i)-a(i-1)}$ on successive intervals. In particular a repeated vertex inserts an identity. Equation~\eqref{subst} gives all the simplicial identities in~$\ncat$.

\begin{proposition}\label{barprop}
Forgetting the coloured factors and evaluating the ordinary ones defines a natural transformation of~$\ncat$-valued diagrams
\begin{equation}\label{Q}
 Q\colon X_{\G}\longrightarrow\pi^* B_\bullet\G
\end{equation}
which is a biequivalence at every ordinal. In particular~$X_{\G}$ is a fair category in~$\cat$ and determines a fair 3-category.
\end{proposition}

\begin{proof}
Labellings of~$K$ constant along coloured edges correspond bijectively to labellings of~$\pi K$. On each summand, dropping the contractible factors and applying Proposition~\ref{strict} to the others gives a biequivalence. This includes the all-coloured case, where only one vertex remains.

For an injection~$i\colon J\to K$ consider an ordinary edge of~$J$ whose image contains~$r$ ordinary edges. By iterating~\eqref{strong}, evaluation of the interval product is the Gray product of the evaluated factors. The coloured entries are constant identities, so~\eqref{subst} reduces this product to~$P_r$, even for~$r=0$. Both routes forget the intervals corresponding to coloured edges of~$J$ and agree on vertices. We obtain
\begin{equation*}
 Q_J X_{\G}(i)=B(\pi i) Q_K
\end{equation*}
as pseudofunctors. For vertical~$i$, two-out-of-three gives the required biequivalence of~$X_{\G}(i)$. The canonical embedding of strict 2-categories into fair 2-categories preserves discrete objects, products over discrete objects and equivalences~\cite[\S\S4.17 and~4.23]{Kock}. Applied levelwise it gives the last assertion.
\end{proof}

The structure maps of~$X_{\G}$ are strict 2-functors. When a Gray interchanger is nontrivial,~\eqref{twoorders} shows why~$Q$ requires the larger category~$\ncat$ even on a single ordinary edge.

\subsection{Detecting triequivalences}

Write~$h_1\G$ for the category with the same objects as~$\G$ and arrows the equivalence classes of objects in each hom 2-category. An inverse class for~$[f]$ is represented by a~$g$ with~$fg\simeq 1_x$ and~$gf\simeq 1_y$, precisely the data witnessing that~$f\colon x\to y$ is an equivalence. For fair categories Kock's truncation~$\tau_{0*}$ takes the corresponding classes in every edge fibre and interprets the resulting fair set-valued category as an ordinary category~\cite[\S\S4.12--4.17 and~4.22]{Kock}. On~$\U_x$ it yields a singleton.

\begin{proposition}\label{detect}
The assignment~$\G\mapsto X_{\G}$ is functorial for strict Gray-functors. For such a functor~$F\colon\G\to\mathcal H$, the fair map~$X_F$ is an equimorphism if and only if~$F$ is a triequivalence. This holds also after passage to fair 3-categories.
\end{proposition}

\begin{proof}
Apply~$F$ to each letter and each box label, keeping all occurrences and offsets. A box whose label becomes an identity remains a box. Hence~\eqref{sort} and normal representatives are preserved. Strict preservation of the Gray interchanger preserves~$c$, so~\eqref{transport} and~\eqref{horizontal} give strict local 2-functors~$\Sg(F)$ preserving~$M$ and the~$\U_x$. They induce a natural transformation of the coloured diagrams, compatible with identities and composition. The chosen unitors and single-box sections are preserved as well.

On each hom the equality~$E_{\mathcal H}\Sg(F)=F E_{\G}$ holds including the compositors. By two-out-of-three the local maps of~$\Sg(F)$ are biequivalences exactly when the local maps of~$F$ are. The maps of unit fibres are always biequivalences. These are precisely the local tests for a fair equimorphism. For the remaining test, evaluation gives an isomorphism
\begin{equation}\label{h1}
 \tau_{0*}X_{\G}\cong h_1\G
\end{equation}
by the local biequivalences,~\eqref{strong} and~$Ee_x=1_x$. It is natural in~$F$, so essential surjectivity agrees on the two sides. The same tests apply after the strict-to-fair embedding, which reflects equivalences and gives the same truncation on strict 2-categories~\cite[\S\S4.17 and~4.22--4.23]{Kock}.
\end{proof}

\section{Classifying spaces}\label{realization}

The comparison~\eqref{Q} also gives a realization of the constructed fair models. Let~$\mathrm B_2$ be the classifying space functor on bicategories and homomorphisms obtained by taking the nerve and realization of the Grothendieck construction on the pseudosimplicial nerve~\cite[Definition~3.1 and pp.~237--238]{CCG}. It has CW values and sends biequivalences to homotopy equivalences~\cite[Facts~4.1 and~4.3]{CeH}. For a fair category~$X$ in~$\cat$ put
\begin{equation}\label{real}
 \mathcal R(X)=\operatorname*{hocolim}_{K\in\fdel^{\op}}\mathrm B_2 X(K)\,.
\end{equation}
We compare this space with the tricategorical classifying space~$\mathrm B_3$ of Cegarra and Heredia~\cite{CeH}. Write~$\simeq$ between spaces for a zigzag of weak homotopy equivalences.

\begin{theorem}\label{space}
For every Gray-category~$\G$ there are weak equivalences
\begin{equation*}
 \mathcal R(X_{\G})\simeq |\mathrm B_2 B_\bullet\G|\simeq \mathrm B_3\G\,.
\end{equation*}
In particular if~$\T\trieq\G$, then~$\mathcal R(X_{\G})\simeq\mathrm B_3\T$.
\end{theorem}

\begin{proof}
We first remove the coloured edges. The functor~$\pi^{\op}\colon\fdel^{\op}\to\Delta^{\op}$ is homotopy final. Indeed, the opposite of~$([n]\downarrow\pi^{\op})$ is~$(\pi\downarrow[n])$. An object of the latter is a coloured ordinal with a nondecreasing labelling by~$[n]$, constant along coloured edges. Append an ordinary edge ending at a new vertex labelled~$n$ and extend each map by taking the new vertex to the new vertex. The old vertices and the new last vertex give natural transformations to this endofunctor from the identity and from the constant one-vertex object labelled~$n$. This contracts the nerve of the comma category.

Proposition~\ref{barprop}, homotopy invariance of homotopy colimits and cofinality~\cite[Proposition~4.7 and Theorem~6.7]{Dug} now give
\begin{equation}\label{cofinal}
 \mathcal R(X_{\G})\simeq
 \operatorname*{hocolim}_{\Delta^{\op}}\mathrm B_2 B_\bullet\G\,.
\end{equation}
The two steps use the map induced by~$Q$ and the change of index along~$\pi^{\op}$, respectively. For any simplicial object in bicategories and homomorphisms, applying~$\mathrm B_2$ gives the degreewise realization of a bisimplicial set by the functorial category construction above. Its latching inclusions are realizations of simplicial subsets, since in each degree the latching set is the union of the degenerate simplices in the outer direction. The simplicial space is therefore Reedy cofibrant. The homotopy colimit in~\eqref{cofinal} maps by a weak equivalence to the ordinary realization~\cite[Proposition~20.3]{Dug}.

It remains to compare the bar construction with the Segal nerve~$S_\bullet\G$ of~\cite[Definition~4.12]{CeH}. In degree~$n$ this is the bicategory of unitary homomorphic lax functors~$[n]\to\G$, with the transformations and modifications of that definition. Extension from the consecutive edges gives a biequivalence
\begin{equation*}
 D_n\colon B_n\G\longrightarrow S_n\G
\end{equation*}
by~\cite[Lemma~2.4 and Proposition~4.13]{CeH}. We check that these maps are simplicial for the Gray input. This is important because a degreewise comparison alone would not give a map on realizations.

In the extension formulas of~\cite[Appendix~A.2, pp.~2056--2058]{CeH}, written in execution order, a string is extended to an interval of length~$r$ by~$P_r$. On objects the comparison for splitting an interval is built from associators and units, hence is an identity here. A tuple of 2-cells extends by~$P_r$ on that interval. Its splitting constraint is again an identity, since the two bracketings agree and all associator naturality cells are identities. The same interval formula applies to tuples of 3-cells. The compositor of~$D_n$ on this interval, however, is the compositor of~$P_r$. Indeed the recursion starts with the identity on a single edge, then applies the binary compositor followed by the image of the shorter compositor. Empty intervals have the constant data of~$P_0$ by unitarity, including identity components of modifications at identity arrows~\cite[Appendix, (CR6)]{CeH}.

Let~$a\colon[m]\to[n]$ be monotone. Restriction~$a^*$ simply reindexes intervals~\cite[\S2.2]{CeH}. Fix~$[i,j]\subseteq[m]$, put~$t=j-i$ and let~$r_h=a(h)-a(h-1)$ for~$i<h\le j$. Write~$u_h,v_h$ for the corresponding blocks of two composable rows~$u,v$ on~$[a(i),a(j)]$. If~$\chi_s$ is the compositor of~$P_s$, the compositor of~$D_m B(a)$ on this interval is
\begin{equation*}
 P_t\bigl((\chi_{r_h}(u_h,v_h))_h\bigr)
 \circ\chi_t\bigl((P_{r_h}u_h)_h,(P_{r_h}v_h)_h\bigr)
 =\chi_{a(j)-a(i)}(u,v)
\end{equation*}
by~\eqref{subst}. The right side is the compositor of~$a^*D_n$. This includes zero-length blocks and~$i=j$. Together with agreement on cells and units this proves the strict equality
\begin{equation*}
 a^*D_n=D_m B(a)\qquad (a\colon[m]\to[n])\,.
\end{equation*}
Applying~$\mathrm B_2$ and realizing thus gives a weak equivalence to~$|\mathrm B_2 S_\bullet\G|$ by Reedy cofibrancy and~\cite[Theorem~3.5]{Dug}. The latter space is homotopy equivalent to~$\mathrm B_3\G$ by~\cite[Theorem~4.14]{CeH}. The final assertion follows from invariance under triequivalence~\cite[Corollary~5.7(ii)]{CeH}.
\end{proof}

\begin{corollary}\label{types}
Every CW homotopy 3-type is weakly equivalent to~$\mathcal R(X_{\G})$ for some~$X_{\G}$ whose associated fair 3-category is a fair 3-groupoid.
\end{corollary}

\begin{proof}
By the recursive criterion of~\cite[\S\S7.3 and~7.7]{Kock} and~\eqref{h1}, the condition is that~$h_1\G$ be a groupoid and every~$\G(x,y)$ a bigroupoid. Indeed the latter condition says that all its arrows are equivalences and all its 2-cells invertible. Both properties are invariant under the local biequivalences, which induce equivalences on hom categories and are essentially surjective up to equivalence on objects.

For a connected pointed CW 3-type choose a bicategorical group realizing it by~\cite[Proposition~5.12]{CeH}. Its one-object suspension has the two groupoid properties above. Pass to a triequivalent Gray-category. A triequivalence induces an equivalence on~$h_1$. For objects outside its image, composition with an object equivalence on either side is a biequivalence on hom bicategories, with inverse up to equivalence induced by a quasi-inverse. Thus all the target homs are again bigroupoids. Apply Theorem~\ref{space}. For a general CW 3-type choose one base point in each component and take the disjoint union of the resulting Gray-categories. The coloured diagrams split as the corresponding coproduct, since every ordinal is nonempty and connected by its edges. Both~$\mathrm B_2$ and the simplicial replacement defining the homotopy colimit preserve this disjoint union.
\end{proof}

\section{Braiding at a weak unit}\label{example}

The weak unit carries a trace of the original interchange that can be read using only operations in~$\Sg$. Let~$e=e_x$ and write~$\End_{\Sg}(e)$ for the category of diagrams~$e\Rightarrow e$ and 3-cells between them, with strict monoidal product~$\se$. The analogous category~$\End_{\G}(1_x)$ has the Gray braiding
\begin{equation}\label{graybraid}
 \sigma_{b,a}=\chi_{1,b;a,1}\colon b\se a\Longrightarrow a\se b\,.
\end{equation}
Indeed, naturality is that of~$\chi$, the unit identities are its cubical normalization, and the two hexagons are the string comparisons of Section~\ref{gray}. We give a contraction formula for the braiding on~$\End_{\Sg}(e)$, in the setting of the weak-unit construction of Joyal and Kock~\cite[\S1]{JK3}.

Let~$m=\lambda_e=\rho_e\colon e^2\Rightarrow e$ and let~$n\colon e\Rightarrow e^2$ be the reverse box. Use the identity-labelled isomorphisms
\begin{equation*}
 \eta\colon 1_e\Longrightarrow n\se m\,,\qquad
 \varepsilon\colon m\se n\Longrightarrow 1_{e^2}\,.
\end{equation*}
For~$a,b\colon e\Rightarrow e$, put~$A=a\tens 1_e$ and~$B=1_e\tens b$. Inserting~$\eta$ and using inverse unitor naturality gives
\begin{align*}
 \alpha_a\colon a&\longrightarrow n\se m\se a\longrightarrow n\se A\se m\,,\\
 \beta_b\colon b&\longrightarrow n\se m\se b\longrightarrow n\se B\se m\,.
\end{align*}
The second arrows use~$\rho$ and~$\lambda$, respectively. Both isomorphisms have identity labels by~\eqref{neutralc}.

\begin{proposition}\label{braiding}
Contracting the middle~$m\se n$ by~$\varepsilon$ gives isomorphisms
\begin{equation}\label{contractions}
 \begin{aligned}
 u\colon n\se A\se m\se n\se B\se m&\longrightarrow n\se(a\tens b)\se m\,,\\
 v\colon n\se B\se m\se n\se A\se m&\longrightarrow n\se(a\tens b)\se m\,.
 \end{aligned}
\end{equation}
The maps
\begin{equation}\label{braid}
 s_{b,a}=(\alpha_a\se\beta_b)^{-1}\circ u^{-1}\circ v\circ(\beta_b\se\alpha_a)
 \colon b\se a\Longrightarrow a\se b
\end{equation}
form a braiding on~$\End_{\Sg}(e)$. Evaluation is a braided monoidal equivalence to~$\End_{\G}(1_x)$, strict on the monoidal product.
\end{proposition}

\begin{proof}
At a one-letter join evaluation preserves stacking strictly by Lemma~\ref{shuffle}. On the indicated endomorphism category it is fully faithful by~\eqref{3cells} and surjective on objects by the single boxes.

The two targets of the contractions agree by~\eqref{twoorders}. To compute the labels, temporarily omit the outer~$n$ and~$m$. In~$A\se(m\se n)\se B$ the two boxes of~$m\se n$ consume and then restore the whole two-wire frontier. Thus no event crosses the pair, and the same holds with~$A,B$ reversed. After applying~$\varepsilon$, the first order~$A,B$ is normal and the second order~$B,A$ requires the block exchange. For example, by~\eqref{transport} and~\eqref{neutralc},
\begin{equation*}
 E(1_B\se\varepsilon\se 1_A)=c_{B,A}\circ c_{B\se m\se n,A}^{-1}=c_{B,A}\,,
\end{equation*}
since the source list is normal. Interchanging~$A$ and~$B$ gives~$c_{A,B}=1$. The exterior neutral boxes leave the labels unchanged. Hence
\begin{equation*}
 Eu=1\,,\qquad Ev=\chi_{1,Eb;Ea,1}\,,\qquad Es_{b,a}=\sigma_{Eb,Ea}\,.
\end{equation*}
Strict monoidality and faithfulness now give naturality, the unit identities and both hexagons for~$s$.
\end{proof}

\paragraph{A counterexample to symmetry.}
Consider a Gray-category with one object and one 1-cell. Its 2-cells are integers under addition. Each integer has automorphism group~$\mathbb Z$, with no 3-cells between distinct integers. All operations on 3-cell labels are addition. Put
\begin{equation*}
 P(a,b)=a+b\,,\qquad \chi_{a,b;c,d}=bc\in\operatorname{Aut}(a+b+c+d)\,.
\end{equation*}
Commutativity of addition gives the strict hom 2-category and naturality. The cubical unit conditions follow from multiplication by zero. For three successive pairs the compositor axiom is~$bc+(b+d)e=de+b(c+e)$. For successive triples~$(a,b,c)$ and~$(d,e,f)$ the two bracketings give
\begin{equation*}
 c(d+e)+bd=(b+c)d+ce=bd+cd+ce\,.
\end{equation*} Hence the cubical product is strictly associative with strict object unit, as required. Take~$a=b$ to be the single box with integer label~$1$. Then~$Es_{a,a}=1\in\operatorname{Aut}(2)$, so~$E(s_{a,a}^2)=2\ne 0=E(1_{a\se a})$. Thus strict interchange in~\eqref{twoorders} does not force the induced braiding to be symmetric.

\newcommand{\doiurl}[1]{\mbox{\href{https://doi.org/#1}{\textsc{doi}: \nolinkurl{#1}}}}
\newcommand{\arxivurl}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv: \nolinkurl{#1}}}}


\begin{thebibliography}{CCG10}
\raggedright

\bibitem[CCG10]{CCG}
P.~Carrasco, A.~M. Cegarra and A.~R. Garzón.
Nerves and classifying spaces for bicategories.
\emph{Algebraic \& Geometric Topology} \textbf{10} (2010), 219--274.
\doiurl{10.2140/agt.2010.10.219}.

\bibitem[CH14]{CeH}
A.~M. Cegarra and B.~A. Heredia.
Comparing geometric realizations of tricategories.
\emph{Algebraic \& Geometric Topology} \textbf{14} (2014), 1997--2064.
\doiurl{10.2140/agt.2014.14.1997}.

\bibitem[CH25]{CH}
C.~Chanavat and A.~Hadzihasanovic.
\emph{Semi-strictification of $(\infty,n)$-categories} (2025).
\arxivurl{2507.00146v1}.

\bibitem[DV22]{DelV}
A.~Delpeuch and J.~Vicary.
Normalization for planar string diagrams and a quadratic equivalence algorithm.
\emph{Logical Methods in Computer Science} \textbf{18} (2022), no.~1, article~10.
\doiurl{10.46298/LMCS-18(1:10)2022}.

\bibitem[DiV23]{DV}
N.~Di Vittorio.
A Gray-categorical pasting theorem.
\emph{Theory and Applications of Categories} \textbf{39} (2023), no.~5, 150--171.
\doiurl{10.70930/tac/1l9k8c4l}. \arxivurl{2205.15486v2}.

\bibitem[DL23]{DVL}
N.~Di Vittorio and G.~Lobbia.
\emph{Some remarks on the interchange in Gray-categories} (2023).
\arxivurl{2310.03503v1}.

\bibitem[Dug]{Dug}
D.~Dugger.
\emph{A primer on homotopy colimits}.
\href{https://pages.uoregon.edu/ddugger/hocolim.pdf}{Lecture notes}.

\bibitem[GG09]{GG}
R.~Garner and N.~Gurski.
The low-dimensional structures formed by tricategories.
\emph{Mathematical Proceedings of the Cambridge Philosophical Society}
\textbf{146} (2009), no.~3, 551--589.
\doiurl{10.1017/S0305004108002132}. \arxivurl{0711.1761v2}.

\bibitem[GPS95]{GPS}
R.~Gordon, A.~J. Power and R.~Street.
\emph{Coherence for Tricategories}.
Memoirs of the American Mathematical Society \textbf{117} (1995), no.~558.
\doiurl{10.1090/memo/0558}.

\bibitem[Gur13]{Gur}
N.~Gurski.
\emph{Coherence in Three-Dimensional Category Theory}.
Cambridge Tracts in Mathematics 201. Cambridge University Press, 2013.
\doiurl{10.1017/CBO9781139542333}.

\bibitem[JK07]{JK3}
A.~Joyal and J.~Kock.
Weak units and homotopy 3-types.
In \emph{Categories in Algebra, Geometry and Mathematical Physics},
Contemporary Mathematics 431. American Mathematical Society, 2007, 257--276.
\doiurl{10.1090/conm/431/08277}. \arxivurl{math/0602084v3}.

\bibitem[JK13]{JK}
A.~Joyal and J.~Kock.
Coherence for weak units.
\emph{Documenta Mathematica} \textbf{18} (2013), 71--110.
\doiurl{10.4171/DM/392}. \arxivurl{0907.4553v1}.

\bibitem[Koc06]{Kock}
J.~Kock.
Weak identity arrows in higher categories.
\emph{International Mathematics Research Papers} \textbf{2006} (2006), article~69163.
\doiurl{10.1155/IMRP/2006/69163}. \arxivurl{math/0507116v3}.

\bibitem[Sim98]{Sim}
C.~Simpson.
\emph{Homotopy types of strict 3-groupoids} (1998).
\arxivurl{math/9810059v1}.

\bibitem[Sun26]{Sun}
Z.~Sun.
\emph{Strict composition and weak units in dimension four} (2026).
\href{https://hexagonmath.org/2612.01452v1}{Hexagon 2612.01452v1}.

\end{thebibliography}
\end{document}